\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage{xcolor}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\lcmop}{\operatorname{lcm}}
\newcommand{\Cube}{\mathcal{C}}
\newcommand{\Tr}{\mathcal{T}}
\newcommand{\Gcl}{\mathcal{G}}

\title[LCM-closures]{LCM-Closures of Strong Divisibility Sequences}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{19 December 2026 \quad Version 2\quad DOI \href{https://doi.org/10.5281/zenodo.25426223}{10.5281/zenodo.25426223}}
\usepackage[T1]{fontenc}\usepackage{lmodern}

\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={LCM-Closures of Strong Divisibility Sequences},pdfauthor={C. M. Hong}}

\begin{document}
\hypersetup{pdftitle={LCM-Closures of Strong Divisibility Sequences},pdfauthor={C. M. Hong}}

\begin{abstract}
For a finite set $Q$ of positive integers let $\Cube(Q)$ be the set of least common
multiples of its subsets.  For a strong divisibility sequence $(a_n)$ with
LCM-sequence $c_n$ and active set $R=\{n:c_n>1\}$, we show that
$\lcmop(a_s:s\in S)$ is determined exactly by the trace of the divisor ideal of $S$
on $R$, and that distinct traces give distinct least common multiples.  Every finite
union-closed family arises in this way from some squarefree strong divisibility
sequence, whereas for $b^n-1$, repunits, and Fibonacci and Lucas sequences $R$
contains almost all indices and the closure is governed rigidly by divisibility
antichains; for example $\{2^a-1:2\le a\le K\}$ generates exactly $Q(K)-1$ distinct
least common multiples, where $Q(K)$ counts the primitive subsets of
$\{1,\ldots,K\}$.  We also give an exact criterion for the closure to be closed
under GCD.  For arbitrary irredundant families of excess $e=|\Cube(Q)|-|Q|-1$ we
prove a skeleton normal form, show that every finite meet-semilattice occurs as a
skeleton (so the skeleton shapes are counted by lattices on $e+1$ elements, and
number $2^{\Theta(e^{3/2})}$), classify the closures whose generators avoid the
skeleton, give explicit criteria for chain skeletons and for $e\le3$, and count
closure types: exactly at $e=1$, and up to $\log N_e(k)=k\log k+O_e(k)$ for every
fixed $e$.
\end{abstract}

\maketitle


\section{Introduction}

For a finite set $Q=\{q_1,\ldots,q_K\}$ of positive integers define
\[
 \Cube(Q)=\{\lcmop(q_i:i\in S):S\subseteq[K]\},
\]
with the empty LCM equal to $1$.  This is the finite join-semilattice generated by
$Q$ in the divisibility order.  The purpose of this paper is to describe these
closures when the generators are selected terms of a strong divisibility sequence,
and to contrast the rigid behaviour of the classical sequences with the full
combinatorial freedom available in general.
In a related construction, finite atomic lattices arise as LCM lattices of monomial ideals \cite{Mapes}. Here the generators are integers that may divide one another, and we also impose arithmetic constraints on their origin. We study how the sequence restricts possible joins, and how a bound on the number of extra joins restricts the resulting families.

A sequence $(a_n)_{n\ge1}$ of positive integers is a \emph{strong divisibility
sequence} if
\[
 \gcd(a_m,a_n)=a_{\gcd(m,n)}\qquad(m,n\ge1).
\]
Its \emph{LCM-sequence} is
\[
 c_1=a_1,\qquad
 c_n=\frac{\lcmop(a_1,\ldots,a_n)}{\lcmop(a_1,\ldots,a_{n-1})}\quad(n\ge2).
\]
Bliss, Fulan, Lovett and Sommars \cite{BFLS} proved the general divisor-product
factorization for strong divisibility sequences, and Nowicki \cite{Nowicki} proved
that the factors in this factorization are precisely the LCM-sequence:
\begin{equation}\label{eq:nowicki}
 a_n=\prod_{d\mid n}c_d.
\end{equation}
Bousla and Farhi \cite{BouslaFarhi} developed further LCM identities and estimates.

The first result below removes the hypothesis $c_n>1$ that is natural in the
antichain formulation.  Put
\[
 R=\{n\ge1:c_n>1\},\qquad
 D(S)=\{d\ge1:d\mid s\text{ for some }s\in S\}.
\]
For a finite index set $I$ define the trace family
\[
 \Tr_R(I)=\{R\cap D(S):S\subseteq I\}.
\]

\begin{theorem}[Trace theorem]\label{thm:trace-intro}
Call $U\subseteq R$ divisor-closed in $R$ if $d\in R$, $u\in U$ and $d\mid u$ imply $d\in U$. The map $\Psi(U)=\prod_{d\in U}c_d$ is injective on all finite divisor-closed subsets of $R$, including the empty set.
For every finite $I\subset\N$ the map
\[
 R\cap D(S)\longmapsto \lcmop(a_s:s\in S)
\]
is a well-defined isomorphism of join-semilattices from $\Tr_R(I)$, with join given
by union, onto $\Cube(\{a_i:i\in I\})$.  In particular,
\[
 |\Cube(\{a_i:i\in I\})|=|\Tr_R(I)|.
\]
If $I\subseteq R$, the traces are in bijection with the antichains of $(I,\mid)$.
\end{theorem}

Thus the exact invariant is not the divisor ideal itself, but its trace on the
\emph{active index set} $R$.  This resolves automatically the small exceptional
indices in Fibonacci and Lucas sequences.

At the opposite extreme, the trace description is universal.

\begin{theorem}[Universality]\label{thm:univ-intro}
Every subset $R\subseteq\N$ occurs as the active set of a squarefree strong
divisibility sequence.  Moreover every finite union-closed family containing the
empty set is isomorphic to the LCM-closure of finitely many terms of such a
sequence.
\end{theorem}

So strong divisibility by itself does not force antichain rigidity; that rigidity is
a consequence of the active set $R$ being large in the classical examples.

The trace model also identifies exactly when the LCM-closure is closed under arithmetic GCD.
For $i\in I$ write $B_i=R\cap D(i)$.

\begin{theorem}[GCD criterion]\label{thm:gcd-intro}
The closure $\Cube(\{a_i:i\in I\})$ is closed under arithmetic GCD if and only if
$\Tr_R(I)$ is closed under intersection.  Equivalently,
\[
 R\cap D(\gcd(i,j))\in\Tr_R(I)\qquad(i,j\in I).
\]
In all cases $\gcd(\Psi(U),\Psi(V))=\Psi(U\cap V)$ for traces $U,V$, where
$\Psi(U)=\prod_{d\in U}c_d$; so when the closure is GCD-closed, the trace
isomorphism carries LCM and GCD to union and intersection.
\end{theorem}

For arbitrary integer families we also give a structural and enumerative theory of
bounded excess.  If $Q$ is irredundant, put
\[
 e(Q)=|\Cube(Q)|-|Q|-1.
\]
Complementing inside the largest extra element turns the closure into a finite
meet-semilattice made of the generators and an $e$-element \emph{skeleton}
(Theorem~\ref{thm:skeleton}).  Every finite meet-semilattice occurs as a skeleton, so
the skeleton shapes at excess $e$ are counted by the lattices on $e+1$ elements
(Theorem~\ref{thm:skeletoncount}).  When no generator lies below the skeleton, as
always happens at excess one, the generators form a rooted forest and the closure is
classified by traces on the skeleton (Theorem~\ref{thm:foresttrace}); explicit
criteria cover chain skeletons and $e\le3$ (Theorems~\ref{thm:chainskel}
and~\ref{thm:vskel}).  Section~\ref{sec:enumeration} counts closure types.

The classical consequence concerns $a_n=b^n-1$, where $c_n=\Phi_n(b)$; hence
$R=\N$ for $b\ge3$ and $R=\N\setminus\{1\}$ for $b=2$.  Consequently, for
Mersenne numbers and $I=\{2,\ldots,K\}$,
\[
 |\Cube(\{2^a-1:2\le a\le K\})|=Q(K)-1,
\]
where $Q(K)$ denotes the number of primitive subsets of $\{1,\ldots,K\}$.  The
exponential growth constant exists \cite{Angelo}; combining McNew's lower bound
\cite{McNew} with the upper bound of Liu--Pach--Palincza \cite{LPP} gives
\[
 1.572939<\alpha<1.574445,
 \qquad Q(K)=\alpha^{K+o(K)}.
\]
Sections~\ref{sec:trace}--\ref{sec:examples} treat strong divisibility sequences,
Sections~\ref{sec:excess}--\ref{sec:enumeration} bounded excess, and
Section~\ref{sec:general} finite linear spaces; the computational checks are
summarized in Appendix~\ref{sec:comp}.

\section{Record chains and the trace theorem}\label{sec:trace}

Fix a prime $p$ and put $f_p(n)=v_p(a_n)$.  Strong divisibility gives
\begin{equation}\label{eq:minf}
 f_p(\gcd(m,n))=\min\{f_p(m),f_p(n)\}.
\end{equation}
Since
$v_p(\lcmop(a_1,\ldots,a_n))=\max_{k\le n}f_p(k)$, one has $p\mid c_n$ exactly
when
\[
 f_p(n)>\max_{k<n}f_p(k).
\]
Here the maximum over an empty set of valuations is zero. Call such an $n$ a \emph{$p$-record}.

\begin{lemma}[Record chain]\label{lem:record}
For each prime $p$, the $p$-records form a chain under divisibility.
\end{lemma}

\begin{proof}
Let $n<n'$ be $p$-records.  Since $f_p(n')>f_p(n)$, equation
\eqref{eq:minf} gives
\[
 f_p(\gcd(n,n'))=f_p(n).
\]
If $\gcd(n,n')<n$, the left side is at most $\max_{k<n}f_p(k)<f_p(n)$, a
contradiction.  Hence $n\mid n'$.
\end{proof}

\begin{lemma}\label{lem:rho}
For $s\ge1$, $f_p(s)$ equals $f_p(\rho)$, where $\rho$ is the largest $p$-record dividing $s$; if no $p$-record divides $s$, then $f_p(s)=0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:record}, the $p$-records dividing $s$ form an initial segment $n_1,\ldots,n_j$ of the record chain; put $f_p(n_0)=0$. If $j\ge1$, then \eqref{eq:minf} for $n_j$ and $s$ gives $f_p(s)\ge f_p(n_j)$. For the reverse inequality, let $n_{j+1}$ be the next record, if there is one. If $n_{j+1}\le s$, then $\gcd(n_{j+1},s)<n_{j+1}$, so
\[
\min\{f_p(n_{j+1}),f_p(s)\}=f_p(\gcd(n_{j+1},s))\le\max_{k<n_{j+1}}f_p(k)=f_p(n_j)<f_p(n_{j+1}),
\]
and hence $f_p(s)\le f_p(n_j)$. Otherwise every record not exceeding $s$ is among $n_1,\ldots,n_j$, and $f_p(s)\le\max_{k\le s}f_p(k)=f_p(n_j)$.
\end{proof}

\begin{proposition}[Arbitrary-subset product formula]\label{prop:product}
For every finite $S\subset\N$,
\[
 \lcmop(a_s:s\in S)=\prod_{d\in D(S)}c_d
 =\prod_{d\in R\cap D(S)}c_d.
\]
\end{proposition}

\begin{proof}
For $S=\varnothing$ both sides equal one. Suppose $S\ne\varnothing$ and fix $p$. If $D(S)$ contains no $p$-record, both valuations vanish by Lemma~\ref{lem:rho}. Otherwise the $p$-records in $D(S)$ form an initial segment of the chain in
Lemma~\ref{lem:record}.  The $p$-adic valuations of the corresponding $c_d$ are the
successive record increments and therefore telescope to $f_p$ of the largest
$p$-record in $D(S)$.  By Lemma~\ref{lem:rho} this equals $\max_{s\in S}f_p(s)$,
which is the $p$-adic valuation of the LCM.  The second
equality follows from $c_d=1$ outside $R$.
\end{proof}

The case $S=\{n\}$ is \eqref{eq:nowicki}.  The point here is the formula for
arbitrary subsets.

\begin{proof}[Proof of Theorem~\ref{thm:trace-intro}]
Every trace is finite and divisor-closed in $R$.
Proposition~\ref{prop:product} shows that the LCM attached to $S$ is exactly
$\Psi(R\cap D(S))$, and traces turn union of index subsets into union of traces.
It remains to prove injectivity.

Let $U,V$ be distinct finite divisor-closed subsets of $R$. After interchanging them if necessary, take $n\in U\setminus V$.  Since $n\in R$, choose a prime
$p\mid c_n$; then $n$ is a $p$-record.  Every $p$-record belonging to $V$ is
comparable with $n$ by Lemma~\ref{lem:record}.  None can be a multiple of $n$,
because $V$ is divisor-closed in $R$ and such a multiple would
force $n\in V$.  Thus all $p$-records in $V$ are proper divisors of $n$, whereas
$U$ contains $n$ and all earlier $p$-records dividing it.  The record increments
therefore give
\[
 v_p(\Psi(V))<v_p(\Psi(U)).
\]
Hence $\Psi$ is injective.

Suppose $I\subseteq R$.  Every subset of $I$ has the same divisor ideal as its
antichain of maximal elements.  If $T$ is an antichain of $I$, the maximal elements
of $R\cap D(T)$ are exactly the elements of $T$, because $T\subseteq R$ and every
other element of $D(T)$ properly divides an element of $T$.  Hence distinct
antichains have distinct traces, which gives the last assertion.
\end{proof}

\section{Universality of the trace model}\label{sec:univ}

The active set $R$ can be arbitrary.

\begin{proposition}\label{prop:anyR}
Let $R\subseteq\N$.  Choose pairwise distinct primes $(p_r)_{r\in R}$ and define
\[
 a_n=\prod_{\substack{r\in R\\r\mid n}}p_r.
\]
Then $(a_n)$ is a squarefree strong divisibility sequence and its LCM-sequence is
\[
 c_n=\begin{cases}p_n,&n\in R,\\1,&n\notin R.\end{cases}
\]
In particular its active set is exactly $R$.
\end{proposition}

\begin{proof}
For $m,n\ge1$,
\[
 \gcd(a_m,a_n)=\prod_{r\in R,\ r\mid m,\ r\mid n}p_r
 =\prod_{r\in R,\ r\mid\gcd(m,n)}p_r=a_{\gcd(m,n)}.
\]
The displayed formula for $c_n$ is immediate: the prime $p_r$ first appears at
index $r$ and thereafter contributes no higher power.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:univ-intro}]
The first assertion is Proposition~\ref{prop:anyR}.  For the second, let
$\mathcal F\subseteq2^X$ be a finite union-closed family containing $\varnothing$,
and choose sets $G_1,\ldots,G_K$ whose unions generate $\mathcal F$ (for instance,
take all nonempty members of $\mathcal F$).  Choose distinct primes $q_x$ indexed by
$x\in X$ and further distinct primes $r_1,\ldots,r_K$.  Apply
Proposition~\ref{prop:anyR} with active set $R=\{q_x:x\in X\}$ and value primes
$P_x$.  Put
\[
 m_i=r_i\prod_{x\in G_i}q_x.
\]
Then
\[
 a_{m_i}=\prod_{x\in G_i}P_x.
\]
Thus LCM of selected terms corresponds exactly to union of the corresponding
$G_i$, and the resulting closure is isomorphic to $\mathcal F$.
\end{proof}

This theorem gives a sharp dichotomy.  The classical sequences below have $R$
cofinite (indeed usually all of $\N$ except one or two initial indices), so their
closures are rigidly controlled by divisibility antichains.  General strong
divisibility sequences can realize every finite union-closed family.

\section{When is the closure a sublattice?}\label{sec:gcd}

The trace theorem also determines arithmetic GCD exactly.

\begin{proposition}\label{prop:gcdtrace}
For $U,V\in\Tr_R(I)$,
\[
 \gcd(\Psi(U),\Psi(V))=\Psi(U\cap V).
\]
\end{proposition}

\begin{proof}
For a fixed prime $p$, the $p$-records contained in any trace form an initial
segment of the global $p$-record chain.  The $p$-adic valuation of $\Psi(U)$ is the
sum of the record increments along that segment.  Intersecting two traces keeps the
shorter segment, so its valuation is the minimum of the two valuations.  This is
exactly the valuation of the arithmetic GCD.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gcd-intro}]
For traces $U,V$, the intersection $U\cap V$ is finite and divisor-closed in $R$. If the closure contains $\gcd(\Psi(U),\Psi(V))$, then this integer equals $\Psi(W)$ for some trace $W$. Proposition~\ref{prop:gcdtrace} gives $\Psi(W)=\Psi(U\cap V)$. Injectivity on finite divisor-closed subsets in Theorem~\ref{thm:trace-intro} gives $W=U\cap V$, so the intersection is a trace. Conversely, if every such intersection is a trace, Proposition~\ref{prop:gcdtrace} gives GCD-closure.  For the equivalent criterion, note that $\Tr_R(I)$ is the
union-closure generated by
\[
 B_i=R\cap D(i),\qquad i\in I.
\]
It is intersection-closed if and only if every $B_i\cap B_j$ belongs to
$\Tr_R(I)$: sufficiency follows by distributing intersection over arbitrary finite
unions.  Finally,
\[
 B_i\cap B_j=R\cap D(\gcd(i,j)).
\]
\end{proof}

For example, let $a_n=3^n-1$ and $I=\{4,6\}$. The two generating traces intersect in $\{1,2\}$, a divisor-closed set outside $\Tr_R(I)$. Indeed $\gcd(80,728)=8$ lies outside the LCM-closure $\{1,80,728,7280\}$. This illustrates why the domain of injectivity in Theorem~\ref{thm:trace-intro} matters.

\begin{corollary}\label{cor:gcdclassical}
Suppose $I$ is finite.
\begin{enumerate}
\item If $R=\N$, the closure is GCD-closed exactly when $I$ is closed under GCD.
\item If $R=\N\setminus\{1\}$, it is GCD-closed exactly when
$\gcd(i,j)\in I\cup\{1\}$ for all $i,j\in I$.
\item If $R=\N\setminus\{1,2\}$, it is GCD-closed exactly when
$\gcd(i,j)\in I$ or $\gcd(i,j)\le2$ for all $i,j\in I$.
\end{enumerate}
\end{corollary}

\begin{proof}
For $g\in R$, the trace $R\cap D(g)$ contains the active index $g$ itself.  Hence it
can be generated from the traces $R\cap D(i)$, $i\in I$, only if $g\in I$.  If
$g\notin R$ in the displayed cases, its trace is empty.  Apply
Theorem~\ref{thm:gcd-intro}.
\end{proof}

\section{Classical strong divisibility sequences}\label{sec:examples}

\subsection{Exponential sequences and repunits}
For $b\ge2$, $a_n=b^n-1$ is a strong divisibility sequence and
\[
 c_n=\Phi_n(b).
\]
Hence $R=\N$ for $b\ge3$, while $R=\N\setminus\{1\}$ for $b=2$.  For the repunits
$R_n=(b^n-1)/(b-1)$, one has $c_1=1$ and $c_n=\Phi_n(b)$ for $n\ge2$, so again
$R=\N\setminus\{1\}$.

\begin{corollary}\label{cor:exp}
Let $b\ge2$ and $I$ be finite, with $1\notin I$ if $b=2$.  Then
\[
 |\Cube(\{b^i-1:i\in I\})|
 =\#\{\text{antichains of }(I,\mid)\}.
\]
The same holds for repunits when $1\notin I$.
\end{corollary}

Let $Q(K)$ be the number of primitive subsets of $\{1,\ldots,K\}$, including the
empty set.  Then
\[
 |\Cube(\{2^a-1:2\le a\le K\})|=Q(K)-1.
\]
Cameron and Erd\H{o}s \cite{CE} initiated the asymptotic study of $Q(K)$.  Angelo
\cite{Angelo} proved that its exponential growth rate exists.  Liu, Pach and
Palincza \cite{LPP} obtained
\[
 1.571068\le\alpha\le1.574445,
\]
and McNew \cite{McNew} improved the lower bound to $1.572939$.  Thus
\[
 Q(K)=\alpha^{K+o(K)},\qquad 1.572939<\alpha<1.574445.
\]

\subsection{Fibonacci and Lucas sequences}
For the Fibonacci sequence, Carmichael's primitive-divisor theorem \cite{Carmichael}
shows that a primitive prime divisor exists for every $n\notin\{1,2,6,12\}$.  At
the two larger exceptions one still has $c_6=4$ and $c_{12}=6$.  Hence
\[
 R_F=\N\setminus\{1,2\}.
\]
The trace theorem therefore removes the exceptional indices automatically.

\begin{corollary}\label{cor:fib}
For every finite $I\subseteq\{3,4,\ldots\}$,
\[
 |\Cube(\{F_i:i\in I\})|
 =\#\{\text{antichains of }(I,\mid)\}.
\]
Moreover this closure is GCD-closed exactly when
$\gcd(i,j)\in I$ or $\gcd(i,j)\le2$ for all $i,j\in I$.
\end{corollary}

Let $P,Q$ be nonzero coprime integers with $P^2-4Q\ne0$, and suppose the ratio of
the roots of $x^2-Px+Q$ is not a root of unity.  Then the Lucas sequence $U_n(P,Q)$,
defined by $U_0=0$, $U_1=1$ and $U_{n+1}=PU_n-QU_{n-1}$, is nondegenerate, and
$(|U_n|)$ is a strong divisibility sequence.  By Bilu, Hanrot and
Voutier \cite{BHV}, $c_n>1$ for every $n>30$.  Thus every finite
$I\subseteq\{31,32,\ldots\}$ has the antichain closure formula.  The trace theorem
itself applies to every finite $I$; computing the closure exactly requires only the
finitely many inactive indices $n\le30$ of the particular sequence.

\section{Bounded excess: a skeleton normal form}\label{sec:excess}

We now return to arbitrary finite integer families.  A set $Q$ is
\emph{irredundant} if no member of $Q$ is the LCM of a subset of the others.  Put
\[
 e(Q)=|\Cube(Q)|-|Q|-1.
\]
The $e(Q)$ remaining elements will be called \emph{extras}.

For a positive integer $M$ and a finite family $A$ of divisors of $M$, let
\[
 \Gcl_M(A)=\{\gcd(a:a\in S):S\subseteq A\},
\]
where the empty GCD is $M$.  Call $A$ \emph{GCD-irredundant} if no element of $A$ is
the GCD of a subset of the others.

\begin{lemma}\label{lem:extras}
If $Q$ is irredundant, the LCM of two extras is extra.  Hence, when $e(Q)>0$, the
extras have a largest element $M$.  Every generator not dividing $M$ is a proper
multiple of $M$, and these generators form a divisibility chain.
\end{lemma}

\begin{proof}
If $x,y$ are extras and $u=\lcmop(x,y)$ were a generator, then $u$ would be the LCM
of the generators used to produce $x$ and $y$.  None of these equals $u$: each
divides $x$ or $y$, and $u\mid x$ together with $x\mid u$ would give $x=u\in Q$.
This contradicts irredundance.  Thus
extras are LCM-closed and have a largest member $M$.

Let $q\in Q$ with $q\nmid M$.  If $q$ were incomparable with a generator $s$ used in
an LCM representation of $M$, then $\lcmop(q,s)$ would be extra and hence divide
$M$, forcing $q\mid M$, a contradiction.  Therefore every generator used for $M$
divides $q$, so $M\mid q$.  Two generators outside $M$ cannot be incomparable,
since their LCM would be an extra larger than $M$.
\end{proof}

\begin{theorem}[Skeleton normal form]\label{thm:skeleton}
Let $Q$ be irredundant with $e(Q)=e>0$.  Let $E$ be its set of extras and $M$ the
largest extra.  Set
\[
 Q_0=\{q\in Q:q\mid M\},\quad
 A=\{M/q:q\in Q_0\},\quad
 H=\{M/x:x\in E\}.
\]
Then:
\begin{enumerate}
\item $H$ has $e$ elements, contains $1$, is GCD-closed, and is disjoint from
$A\cup\{M\}$;
\item $A$ is GCD-irredundant and
\[
 \Gcl_M(A)=\{M\}\cup A\cup H;
\]
\item the generators in $Q\setminus Q_0$ form an arbitrary divisibility chain of
proper multiples of $M$.
\end{enumerate}
Conversely, every choice of data $(M,A,H)$ satisfying (1)--(2), together with any
chain of proper multiples of $M$, produces an irredundant family of excess $|H|$ by
taking
\[
 Q_0=\{M/a:a\in A\}
\]
and adjoining the chain.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:extras}, only $Q_0$ is relevant to elements at most $M$.  For any
subset $S\subseteq Q_0$,
\[
 \frac{M}{\lcmop(S)}=\gcd\left(\frac{M}{q}:q\in S\right).
\]
The LCM-closure generated by $Q_0$ is exactly
$\{1\}\cup Q_0\cup E$, so complementing inside $M$ gives
\[
 \Gcl_M(A)=\{M\}\cup A\cup H.
\]
The set $H$ is GCD-closed because $E$ is LCM-closed, contains $1$ because $M\in E$,
and has size $e$.  GCD-irredundance of $A$ is exactly LCM-irredundance of $Q_0$.
The tail statement is Lemma~\ref{lem:extras}.

Conversely, the complement identity shows that the LCM-closure of $Q_0$ consists
exactly of $1$, the generators $Q_0$, and the $|H|$ values $M/h$ with $h\in H$.
GCD-irredundance gives irredundance of $Q_0$.  Adjoining a chain of proper multiples
of $M$ adds only those generators themselves to the closure and creates no new
extras.
\end{proof}

This theorem gives a uniform bounded-excess theory.  For fixed $e$, the finite
GCD-closed set $H$ is the \emph{skeleton}; all remaining freedom lies in a
GCD-irredundant family $A$ whose only new GCDs are the skeleton values.

We write $x\le y$ for divisibility in a GCD-semilattice.  A finite poset is called a \emph{rooted forest order} if every
principal filter is a chain; equivalently, every element has at most one immediate
successor.

Call the core $L:=\{M\}\cup A\cup H$ of Theorem~\ref{thm:skeleton}
\emph{forest-shaped} if $H$ is a lower order ideal of $L$, that is, if no
$a\in A$ divides an element of $H$.  In the LCM picture this says that no generator
dividing $M$ is a multiple of an extra other than $M$.

\begin{lemma}[Forest lemma]\label{lem:forest}
If the core is forest-shaped, then the induced divisibility order on $A$ is a rooted
forest order.  Every core of excess one is forest-shaped.
\end{lemma}

\begin{proof}
Let $c,a,b\in A$ with $c\mid a$ and $c\mid b$.  If $a,b$ were incomparable, then
$g=\gcd(a,b)$ would be a closure element strictly below both.  It cannot lie in $A$,
since then it would be the GCD of two other generators; hence $g\in H$.  But
$c\mid g$, which is impossible in a forest-shaped core.  Therefore $a$ and $b$ are
comparable, so every principal filter of $A$ is a chain.  At excess one,
$H=\{1\}$, and no $a\in A$ divides $1$.
\end{proof}

\begin{remark}\label{rem:notforest}
From excess two on, a core need not be forest-shaped.  The family
$Q=\{2,3,30,42\}$ is irredundant, and its extras are $6$ and $210$.  Inside $M=210$
the dual family is $A=\{105,70,7,5\}$ with $H=\{1,35\}$.  Here $7\mid35$, and the
principal filter of $7$ in $A$ contains the incomparable elements $70$ and $105$.
\end{remark}

Let $H$ be a finite meet-semilattice with least element $0$.  Call a nonempty order
ideal $U\subseteq H$ \emph{section-principal} if, for every $h\in H$, the
intersection $U\cap\downarrow h$ is a principal ideal.  An \emph{$H$-forest datum}
consists of a rooted forest order $F$ on a finite set $A$ and a map
$\tau:A\to\mathcal I(H)$ into the section-principal ideals such that
\begin{enumerate}
\item $a\le_F b$ implies $\tau(a)\subseteq\tau(b)$;
\item if $a,b$ are incomparable in $F$, then $\tau(a)\cap\tau(b)$ is principal.
\end{enumerate}
The datum is \emph{generating} if the meet-semilattice constructed below is generated
by $A$ (with the empty meet giving the top element).

\begin{theorem}[Forest--trace classification]\label{thm:foresttrace}
Fix a finite set $A$ of generator labels.  Forest-shaped core closure types on the
labelled generators $A$ with skeleton isomorphic to $H$ are in bijection with the
orbits of the automorphism group of $H$ on generating $H$-forest data on $A$.  For
unlabelled types one must quotient in addition by the bijections of $A$ that
preserve the forest order and the traces.

More precisely, from a forest-shaped core $L=\{M\}\cup A\cup H$ as in
Theorem~\ref{thm:skeleton}, set
\[
 \tau(a)=\{h\in H:h\le a\}.
\]
Then $(A,\le,\tau)$ is a generating $H$-forest datum.  Conversely, from any such
datum there is a unique meet-semilattice structure on
$L=H\sqcup A\sqcup\{M\}$ extending the orders on $H$ and $A$, with
$h\le a$ exactly when $h\in\tau(a)$.  Its meets are
\begin{align*}
 a\wedge b&=\min\{a,b\}, && a,b\text{ comparable in }F,\\
 a\wedge b&=h_{a,b}, && a,b\text{ incomparable, }\tau(a)\cap\tau(b)=\downarrow h_{a,b},\\
 a\wedge h&=h_{a,h}, && \tau(a)\cap\downarrow h=\downarrow h_{a,h},
\end{align*}
with the given meet on $H$ and $M\wedge x=x$.  Every finite datum of this kind is
realizable by squarefree integers, and after adjoining an arbitrary chain of proper
multiples of the largest extra it gives an irredundant LCM-family of excess $|H|$.
\end{theorem}

\begin{proof}
An isomorphism of the skeleton with $H$ is determined only up to an automorphism of
$H$, and automorphisms of $H$ act on data by relabelling the traces; this is why
types correspond to orbits.  The forward assertions follow from
Lemma~\ref{lem:forest}.  For $a\in A$ and
$h\in H$, the lower $H$-elements common to $a$ and $h$ are exactly
$\tau(a)\cap\downarrow h=\downarrow(a\wedge h)$.  If $a,b\in A$ are
incomparable, they have no common lower element in $A$ by the rooted-forest
property, so
$\tau(a)\cap\tau(b)=\downarrow(a\wedge b)$ with $a\wedge b\in H$.

Conversely, order $H\sqcup A\sqcup\{M\}$ as stated.  The two trace conditions make
this a partial order.  If two elements of $A$ are incomparable, no element of $A$
can lie below both because $F$ is a rooted forest; hence the displayed principal
intersection supplies their greatest lower bound.  The section-principal condition
does the same for a pair $a,h$, and the remaining cases are immediate.  Thus the
displayed formulas define a meet-semilattice.  The generating hypothesis says
precisely that every element of $H$ is the meet of a nonempty set of generators;
the empty meet is the top $M$, and no element of $H$ is a generator.  The rooted-forest
property also implies irredundance: if $a$ were the meet of generators strictly
above it, those generators would lie in the chain $\uparrow_F a$, and their meet
would be one of them.

Finally every finite meet-semilattice embeds in a Boolean divisor lattice.  Assign a
distinct prime $p_x$ to each $x\in L$ and put
\[
 d_y=\prod_{x\le y}p_x.
\]
Then $\gcd(d_y,d_z)=d_{y\wedge z}$.  With $D=d_M$, the integers
$D/d_a$ ($a\in A$) have, under complement inside $D$, exactly the prescribed core
meet-semilattice.  An arbitrary tail chain is obtained by multiplying $D$ successively
by fresh primes.
\end{proof}

\begin{corollary}[Every skeleton occurs]\label{cor:everyskeleton}
Every finite meet-semilattice with a least element occurs, up to isomorphism, as the
skeleton of an irredundant LCM-closure.
\end{corollary}

\begin{proof}
Let $H$ be the prescribed meet-semilattice.  Represent it by principal ideals
$\phi(h)=\downarrow h$ inside the set $H$.  Enlarge the ground set by two private
points $u_h,v_h$ for each $h\in H$, and put
\[
 U_h=\phi(h)\cup\{u_h\},\qquad V_h=\phi(h)\cup\{v_h\}.
\]
Intersections of two distinct members among the $U_h,V_h$ are principal ideals
$\phi(h\wedge k)$, while $U_h\cap V_h=\phi(h)$.  Thus the intersection closure
consists exactly of the generators $U_h,V_h$, the principal ideals $\phi(h)$, and
the ambient top.  No generator can be an intersection of the others because of its
private point.  The squarefree divisor representation in
Theorem~\ref{thm:foresttrace} converts this to an LCM-closure with skeleton $H$.
\end{proof}

So the skeleton shapes are exactly the finite meet-semilattices, and their
number is a lattice count.

\begin{theorem}[Enumeration of skeleton shapes]\label{thm:skeletoncount}
Let $s_e$ denote the number of isomorphism types of excess-$e$ skeletons.  Then
$s_e$ is exactly the number of unlabeled lattices on $e+1$ elements.  In particular,
for $e=1,2,\ldots$,
\[
 s_e=1,1,2,5,15,53,222,1078,5994,\ldots.
\]
Moreover
\[
 \log_2 s_e=\Theta(e^{3/2}),
 \qquad\text{equivalently}\qquad
 s_e=2^{\Theta(e^{3/2})}.
\]
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:everyskeleton}, the excess-$e$ skeletons are precisely the
finite meet-semilattices with $e$ elements, up to isomorphism.  Every finite
meet-semilattice has a least element.  Adjoin one new top element.  Any pair now has
a common upper bound; since the semilattice is finite, the meet of all common upper
bounds is their least upper bound.  Thus adjoining a top produces a lattice on
$e+1$ elements.  Conversely, deleting the top element of a finite lattice leaves a
meet-semilattice, and these operations are inverse up to isomorphism.

The displayed initial values are the classical enumeration of unlabeled finite
lattices; see Heitzig--Reinhold \cite{HeitzigReinhold} and Gebhardt--Tawn \cite{GebhardtTawn}.  Klotz--Lucht \cite{KlotzLucht} proved a lower
bound of the form $2^{\Omega(n^{3/2})}$ for the number of $n$-element lattices,
while Kleitman--Winston \cite{KleitmanWinston} proved the matching upper bound
$2^{O(n^{3/2})}$.  Replacing $n$ by $e+1$ gives the stated asymptotic order.  If a
bound is stated for labelled lattices, passing to isomorphism classes divides by at
most $(e+1)!=2^{O(e\log e)}$, which does not affect the order $2^{\Theta(e^{3/2})}$.
\end{proof}

Thus enumerating all skeletons is exactly the classical finite-lattice
enumeration problem.

\begin{corollary}[Excess at most three]\label{cor:e3}
Let $Q$ be irredundant.
\begin{enumerate}
\item $e(Q)=0$ if and only if $Q$ is a divisibility chain.
\item If $e(Q)=1$, then $H=\{1\}$ and, after removing the tail chain, the complement
family $A$ is laminar: every two members are comparable or coprime.
\item If $e(Q)=2$, then $H=\{1,h\}$ for some $h>1$.
\item If $e(Q)=3$, exactly two skeleton types are possible:
\[
 1<h_1<h_2
 \qquad\text{or}\qquad
 \gcd(h_1,h_2)=1,
\]
with $H=\{1,h_1,h_2\}$.
\end{enumerate}
Conversely every GCD-irredundant complement family realizing one of these skeletons,
with an arbitrary tail chain, gives an irredundant LCM-family of the corresponding
excess.
\end{corollary}

\begin{proof}
The case $e=0$ follows because any two incomparable generators have an extra LCM.
For $e\ge1$ apply Theorem~\ref{thm:skeleton}.  A one-element GCD-closed skeleton
containing $1$ is $\{1\}$.  A two-element one is $\{1,h\}$.  With three elements,
the two elements above $1$ are either comparable, giving a chain, or incomparable;
in the latter case their GCD must be the only smaller skeleton element, namely $1$.
The laminar statement for $e=1$ is the condition
$\gcd(a,b)\in\{1,a,b\}$.
\end{proof}

The forest--trace theorem classifies the forest-shaped cores.  General cores, where
generators may lie below skeleton elements (Remark~\ref{rem:notforest}), are covered
for chain skeletons at every excess and for all skeletons through excess three by
the explicit criteria below.  Finite lower
semilattices whose join-reducible elements are totally ordered were characterized by
Kulosman and Miller \cite{KulosmanMiller}; after order duality this is closely related
to the chain-skeleton situation below.  The next theorem should be read as an explicit quotient criterion in that arithmetic
setting, not as a new abstract characterization; it covers every chain skeleton,
and hence $e=1$ and $e=2$ completely.

\begin{theorem}[Chain skeletons]\label{thm:chainskel}
Let $Q$ be irredundant and $e\ge1$, and let $m_1\mid m_2\mid\cdots\mid m_e$ be
distinct integers not in $Q$.  Put $Q_{\le k}=\{q\in Q:q\mid m_k\}$, $L_1=Q_{\le1}$
and $L_k=Q_{\le k}\setminus Q_{\le k-1}$ for $k\ge2$.  Then the extras of $Q$ are
exactly $m_1,\ldots,m_e$ if and only if:
\begin{enumerate}
\item the quotients $m_1/q$, $q\in L_1$, are pairwise coprime or comparable, and
do not form a chain;
\item for $2\le k\le e$, $q\in L_k$ and $q'\in Q_{\le k}\setminus\{q\}$, the
quotients $m_k/q$ and $m_k/q'$ are coprime or comparable;
\item for $2\le k\le e$, $q\in L_k$ and $j<k$, one has
$\lcmop(q,m_j)\in L_k\cup\{m_k\}$;
\item for $2\le k\le e$, $m_k$ is the LCM of a subset of $Q_{\le k}$; and
\item $Q\setminus Q_{\le e}$ is a divisibility chain of proper multiples of $m_e$.
\end{enumerate}
In that case $\Cube(Q)=\{1\}\cup Q\cup\{m_1,\ldots,m_e\}$.  Equivalently, these are
the families whose skeleton $H$ is a chain.
\end{theorem}

\begin{proof}
Suppose the extras are $m_1\mid\cdots\mid m_e$.  Condition~(5) is
Lemma~\ref{lem:extras}.  An incomparable pair in $L_1$ has an extra LCM dividing
$m_1$, which must be $m_1$; by complement duality the quotients are coprime.  The
quotients do not form a chain, because $m_1$ is the LCM of a non-chain.  This is~(1).
For $k\ge2$, an incomparable pair with $q\in L_k$ and $q'\in Q_{\le k}$ has an extra
LCM that divides $m_k$ but not $m_{k-1}$, because $q\nmid m_{k-1}$.  So the LCM is
$m_k$, which gives~(2).  For~(3), $\lcmop(q,m_j)$ is a closure element dividing $m_k$.
It is not $1$, and it is not $m_j$ or in $Q_{\le k-1}$, because $q\nmid m_{k-1}$.
Hence it lies in $L_k\cup\{m_k\}$.  Condition~(4) holds because $m_k$ is extra.

Conversely, put $Y=Q_{\le e}\cup\{m_1,\ldots,m_e\}$; we show $Y$ is closed under
pairwise LCM.  Comparable elements have the larger as LCM.  Let $q\in L_k$ and
$q'\in L_{k'}$ be incomparable with $k\ge k'$.  Both divide $m_k$, and their
quotients by $m_k$ are coprime by~(1) when $k=1$ and by~(2) otherwise, so
$\lcmop(q,q')=m_k$.  For $q\in L_k$, $\lcmop(q,m_j)=m_j$ if $j\ge k$, and lies in
$Y$ by~(3) if $j<k$.  Any two of the $m_j$ have the larger as LCM.  By~(5), the
generators outside $Q_{\le e}$ add no further elements.  Finally, $m_1$ occurs
by~(1), and $m_k$ for $k\ge2$ occurs by~(4).
\end{proof}

\begin{theorem}[The non-chain skeleton at excess three]\label{thm:vskel}
Let $Q$ be irredundant, let $x,y$ be incomparable integers, and put
$z=\lcmop(x,y)$, with none of $x,y,z$ in $Q$.  Write $Q_w=\{q\in Q:q\mid w\}$.
Then the extras of $Q$ are exactly $x,y,z$ if and only if:
\begin{enumerate}
\item $Q_x\cap Q_y$ is a divisibility chain;
\item for incomparable $q,q'\in Q_x$ the quotients $x/q,x/q'$ are coprime, and
likewise with $y$ in place of $x$;
\item for incomparable $q,q'\in Q_z$ that do not both divide $x$ and do not both
divide $y$, the quotients $z/q,z/q'$ are coprime;
\item for $q\in Q_z$ and $w\in\{x,y\}$ with $q\nmid w$, one has
$\lcmop(q,w)\in Q_z\cup\{z\}$;
\item $x$ is the LCM of $Q_x$, and $y$ is the LCM of $Q_y$; and
\item $Q\setminus Q_z$ is a divisibility chain of proper multiples of $z$.
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose the extras are $x,y,z$.  The LCM of an incomparable pair in $Q_x\cap Q_y$
would be an extra dividing both $x$ and $y$, and there is none; this gives~(1).  An
incomparable pair in $Q_x$ has an extra LCM dividing $x$, so the LCM is $x$; this
gives~(2).  In~(3) the LCM is an extra dividing $z$ but neither $x$ nor $y$, so it is
$z$.  In~(4), $\lcmop(q,w)$ is a closure element dividing $z$ and a proper multiple of
$w$; the only extra with these properties is $z$.  Condition~(5) holds because $x$
and $y$ are extra, and~(6) is Lemma~\ref{lem:extras}.

Conversely, $Y=Q_z\cup\{x,y,z\}$ is closed under pairwise LCM.  Comparable elements
give the larger.  An incomparable pair of generators lies in $Q_x$, in $Q_y$, or in
neither, by~(1); its LCM is then $x$, $y$ or $z$ by~(2) and~(3).  The LCM of a
generator with $x$ or $y$ lies in $Y$ by~(4), the LCM with $z$ is $z$, and
$\lcmop(x,y)=z$.  Condition~(6) handles the generators outside $Q_z$, and $x,y,z$
all occur by~(5).
\end{proof}

With Corollary~\ref{cor:e3}, these theorems give explicit criteria for every
skeleton through excess three.  A uniform description of non-forest-shaped cores for
arbitrary skeletons remains open.

The lattice literature contains classifications by the number of elements that are
join- or meet-reducible \cite{TPW,BhavaleAware}.  The parameter above is different:
it counts the nonzero join-reducible elements of the generated join-semilattice, and
the skeleton normal form keeps the arithmetic quotient structure visible.

\section{Enumeration at fixed excess}\label{sec:enumeration}

The forest--trace classification also gives a natural enumerative consequence.  A
\emph{labelled closure type} on $k$ generators means a finite LCM join-semilattice
together with distinguished labels $1,\ldots,k$ on its irredundant generators;
isomorphisms are required to preserve those labels.  Let $N_e(k)$ be the number of
such types having excess $e$.

For $e=0$ the closure is a chain, so immediately
\[
 N_0(k)=k!.
\]
The first nontrivial excess admits a particularly transparent Cayley enumeration at
the core level.  Call an excess-one closure a \emph{core closure} if it has no
terminal chain above its unique extra.

\begin{theorem}[Cayley enumeration of excess-one cores]\label{thm:e1core}
Let $m\ge2$.  The number of labelled excess-one core closure types on $m$
generators is
\[
 C_1(m)=(m+1)^{m-1}-m!.
\]
If $t_n$ denotes the number of unlabeled rooted trees on $n$ vertices, then the
number of unlabeled excess-one core types is
\[
 \widetilde C_1(m)=t_{m+1}-1.
\]
Consequently, with Otter's constants $\alpha\simeq2.955765$ and $C>0$,
\[
 \widetilde C_1(m)\sim C\,\alpha^{m+1}(m+1)^{-3/2},
 \qquad C_1(m)\sim(m+1)^{m-1}.
\]
\end{theorem}

\begin{proof}
For excess one the skeleton consists of one element, and every core is
forest-shaped by Lemma~\ref{lem:forest}.  By Theorem~\ref{thm:foresttrace}, a core
is therefore exactly a rooted forest on the
$m$ generator labels, except that a chain does not generate the skeleton and hence
has excess zero.  Cayley's standard ``adjoin a new root'' bijection sends rooted
forests on $m$ labelled vertices to labelled trees on $m+1$ vertices with the new
vertex fixed, giving $(m+1)^{m-1}$ forests.  Exactly $m!$ of them are chains.

The same bijection without labels identifies unlabeled rooted forests on $m$
vertices with unlabeled rooted trees on $m+1$ vertices.  There is exactly one
unlabeled chain, giving $t_{m+1}-1$.  Otter's asymptotic \cite{Otter}
$t_n\sim C\alpha^n n^{-3/2}$ yields the final assertion.
\end{proof}

Allowing a terminal chain gives the exact count for all labelled excess-one closure
types.

\begin{theorem}[Exact enumeration at excess one]\label{thm:e1count}
For $k\ge2$,
\[
 N_1(k)=\sum_{j=2}^k \binom{k}{j}(k-j)!\bigl((j+1)^{j-1}-j!\bigr)
 =k!\sum_{j=2}^k\left(\frac{(j+1)^{j-1}}{j!}-1\right).
\]
Moreover,
\[
 N_1(k)\sim \frac{\mathrm e}{\mathrm e-1}(k+1)^{k-1}.
\]
If $T_k$ denotes the length of the terminal chain in a uniformly chosen labelled
excess-one type, then for every fixed $t\ge0$,
\[
 \Pr(T_k=t)\longrightarrow (1-\mathrm e^{-1})\mathrm e^{-t}.
\]
\end{theorem}

\begin{proof}
For excess one the skeleton consists only of its least element, and every core is
forest-shaped by Lemma~\ref{lem:forest}.  If the core has $j$ generators,
Theorem~\ref{thm:foresttrace} says that their order is an arbitrary
rooted forest: comparable vertices meet in the lower one and incomparable vertices
meet in the skeleton element.  The skeleton is actually generated if and only if
the forest is not a chain.  By the classical Cayley bijection, rooted forests on a
fixed $j$-element labelled set are counted by $(j+1)^{j-1}$: connect every root to a
new vertex to obtain a labelled tree on $j+1$ vertices.  Exactly $j!$ of these
forests are chains.

Choose the $j$ core labels in $\binom{k}{j}$ ways.  The remaining $k-j$ labels form
the unique terminal chain and can be ordered in $(k-j)!$ ways.  Summing gives the
exact formula.

Put $a_j=(j+1)^{j-1}/j!$.  Then
\[
 \frac{a_{j-1}}{a_j}=\left(\frac{j}{j+1}\right)^{j-1}\longrightarrow \mathrm e^{-1}.
\]
Hence $\sum_{j\le k}a_j\sim a_k/(1-\mathrm e^{-1})$, while the subtracted $1$'s
are negligible, proving the asymptotic formula.  For a fixed tail length $t$ the
corresponding summand has $j=k-t$, and the same ratio calculation gives
\[
 \frac{a_{k-t}}{\sum_{j\le k}a_j}\longrightarrow
 (1-\mathrm e^{-1})\mathrm e^{-t}.
\]
\end{proof}

The leading asymptotic order is the same for every fixed excess.

\begin{theorem}[Fixed-excess growth]\label{thm:fixedexcess}
For every fixed integer $e\ge0$,
\[
 \log N_e(k)=k\log k+O_e(k)\qquad(k\to\infty).
\]
Equivalently,
\[
 \lim_{k\to\infty}\frac{\log N_e(k)}{k\log k}=1.
\]
\end{theorem}

\begin{proof}
The case $e=0$ follows from $N_0(k)=k!$.  Fix $e\ge1$.  The closure $\Cube(Q)$ is a finite lattice whose join-irreducible
elements are the $k$ generators.  Each element $y$ is determined by the set $S(y)$ of
generators dividing it.  A join-irreducible generator $q$ has a unique lower cover
$q_*$ in $\Cube(Q)$, and $S(q)=\{q\}\cup S(q_*)$.  List the $e$ extras in the
lexicographic order of their (distinct) support sets $S(x)\subseteq[k]$, so that the
extras are named canonically from the labelled type itself.  Then the labelled type
is determined by the sequence of sets $S(x)$, at most $2^{ek}$ choices, together with
the lower-cover map $q\mapsto q_*$ into the $k+e+1$ canonically named elements, at
most $(k+e+1)^k$ choices: the supports of all generators follow by recursion along
lower covers, and the order of the lattice is inclusion of supports.  So
\[
 N_e(k)\le 2^{ek}(k+e+1)^k,
\]
and $\log N_e(k)\le k\log k+O_e(k)$.  This bound does not require the core to be
forest-shaped.

For the lower bound take a chain skeleton
$h_1<\cdots<h_e$.  Use $2e$ fixed labelled generators $x_i,y_i$ with trace
$\downarrow h_i$, so that $x_i\wedge y_i=h_i$.  Give each of the remaining
$n=k-2e$ generators the full trace $H$ and place those $n$ generators in an
arbitrary rooted forest, with all $x_i,y_i$ as separate roots.  The conditions of
Theorem~\ref{thm:foresttrace} are satisfied and all $h_i$ are generated.  Distinct
rooted forests give distinct labelled closure types.  Thus, for $k>2e$,
\[
 N_e(k)\ge (n+1)^{n-1}=(k-2e+1)^{k-2e-1},
\]
whose logarithm is $k\log k-O_e(\log k)$.  The claimed asymptotic follows.
\end{proof}

These results count closure \emph{types}; each type has infinitely many
arithmetic realizations.

\section{General LCM-closures and finite linear spaces}\label{sec:general}

For $m\ge1$ write
\[
 E(m)=\{(p,j):1\le j\le v_p(m)\}.
\]
Then $E(\lcmop(m_1,\ldots,m_t))=\bigcup_i E(m_i)$.  So LCM-closures are exactly the finite union-closed families, every one of which is
realized by squarefree integers (Theorem~\ref{thm:univ-intro} realizes it by terms of
a single strong divisibility sequence); for background see
\cite{Poonen,BruhnSchaudt}.

The following construction shows that linear-sized closures already contain rich
incidence geometry.  Let $X$ be a finite linear space with $v$ points and $b\ge2$
lines: every line has at least two points and every two points lie on exactly one
line.  Assign distinct primes $p_x$ to the points, put $L=\prod_xp_x$, and for a line
$\ell$ set
\[
 q_\ell=\prod_{x\notin\ell}p_x.
\]

\begin{theorem}\label{thm:linear}
The family $\{q_\ell\}$ is irredundant with $K=b$ generators and
\[
 \Cube=\{1,L\}\cup\{q_\ell\}\cup\{L/p_x:x\in X\}.
\]
Hence $|\Cube|=v+b+2\le2K+2$, with equality exactly for projective planes and
near-pencils.
\end{theorem}

\begin{proof}
Complementing divisors inside $L$ turns LCM into GCD.  The complements of the
$q_\ell$ are the line products $\prod_{x\in\ell}p_x$.  A single line gives itself.
Two or more distinct lines share at most one point, so they give some $p_x$ or $1$.
The value $1$ occurs, because three non-collinear points span three lines with no
common point.  Every point lies on at least two lines when $b\ge2$, so every
$p_x$ occurs.  This gives precisely the displayed closure.  Irredundance follows
because no line is an intersection of other lines.  The inequality and equality
cases are the theorem of de Bruijn and Erd\H{o}s \cite{dBE}.
\end{proof}

Thus no classification of all linear-sized LCM-closures can avoid the complexity of
finite linear spaces.  The skeleton theorem identifies a different tractable scale:
fixed excess.

\section{Concluding remarks}

The active-set formulation separates two phenomena that are conflated if one assumes
$c_n>1$ from the outset.  The arithmetic of a strong divisibility sequence is encoded
by record chains, while the combinatorics of a selected set of terms is encoded by
traces of divisor ideals on the active set $R$.  Classical sequences are rigid
because $R$ is all, or almost all, of $\N$; arbitrary strong divisibility sequences
are universal because $R$ itself can be prescribed freely.

The GCD criterion and the forest--trace classification give two complementary
ways to ask for additional structure.  The main structural question left open is a
uniform description of cores that are not forest-shaped, which first occur at excess
two.  Theorem~\ref{thm:fixedexcess} determines the
first-order logarithmic growth of labelled closure types for every fixed excess, but
several sharper enumerative questions remain: determining the exponential correction
to $k\log k$ for $e\ge2$, enumerating types for a prescribed non-chain skeleton, and
understanding random trace systems.  Elliptic divisibility sequences provide another
natural arithmetic test case, where strong divisibility and primitive-divisor
phenomena coexist but the active set is subtler.

\appendix
\section{Computational checks}\label{sec:comp}

The proofs are exact and do not depend on computation.  The following independent
exact-arithmetic checks were used for error detection; scripts and outputs
are in the supplementary folder \texttt{October\_checks}.  No failure occurred.
\begin{itemize}
\item \emph{Antichain counts.} Direct LCM enumeration gives $Q(K)-1$ for $b=2$ and
$Q(K)$ for $b=3,4,5,7,10$, for all $K\le30$; random samples of $4000$ subsets at
$K=50,100$ showed no collision between distinct antichains.
\item \emph{Trace theorem, GCD criterion, universality.} Tested on Mersenne, repunit,
Fibonacci and Lucas sequences ($U(3,1)$, $U(1,-3)$), on random squarefree strong
divisibility sequences with many inactive indices, on $400$ random index sets each
for Corollary~\ref{cor:gcdclassical}, and on random union-closed families.
\item \emph{Skeleton normal form.} Exhaustive small set-family samples, several
thousand random integer families, and $1120$ random data $(M,A,H)$ for the converse.
\item \emph{Chain and excess-three criteria.} Exhaustive in both directions over all
$2445$ irredundant families of at most six sets on four points and all $29{,}006$
of at most four sets on five points, plus $80{,}000$ random families on six and
seven points (chains of extras up to length $6$) and $130{,}938$ converse tests.
\item \emph{Forest--trace classification.} At excess two, $9$ labelled core types for
$k=3$ (all forest-shaped) and $292$ for $k=4$ ($250$ forest-shaped), matching $9$ and
$250$ generating data.  At excess three, $144$ chain-skeleton types for $k=4$
match $144$ data; the non-chain skeleton gives $3$ and $171$ types against $6$ and
$342$ data, the factor $2$ being its automorphism.
\item \emph{Enumeration.} Excess-one counts for $m\le4$: $1,13,153$ labelled and
$1,4,12$ unlabelled (cores $1,10,101$ and $1,3,8$); every meet-semilattice with at
most $5$ elements was realized as a skeleton.
\end{itemize}

\subsection*{Additional checks of the trace formula}
The proofs do not use the following computations. The script \texttt{trace\_check.py} constructs the entire closure by adjoining one generator at a time. It obtains the record factors by taking ratios of successive prefix least common multiples. Each generated integer is compared with the product prescribed by its trace, and intersections are compared with arithmetic gcds. The program also tests whether two distinct integers were assigned the same trace.

For $a_n=b^n-1$ with $b=2,3,5$ the computed cardinalities agree with direct antichain enumeration for each terminal index $2\le K\le14$, omitting the first index when $b=2$. The trace and gcd checks also pass for all $\binom{12}{5}=792$ selections of five of the first twelve Fibonacci terms, with $F_1=F_2=1$. These tests concern the trace results. The classification and enumeration proofs are mathematical arguments.
\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.


\begin{thebibliography}{99}
\bibitem{Mapes} S. Mapes, \emph{Finite atomic lattices and resolutions of monomial ideals}, \url{https://arxiv.org/abs/1009.1430}.
\bibitem{Angelo} R.~Angelo, A Cameron and Erd\H{o}s conjecture on counting primitive
sets, arXiv:1711.08107 (2017).

\bibitem{BHV} Yu.~Bilu, G.~Hanrot and P.~M.~Voutier, Existence of primitive divisors
of Lucas and Lehmer numbers, \emph{J. Reine Angew. Math.} \textbf{539} (2001),
75--122.

\bibitem{BFLS} N.~Bliss, B.~Fulan, S.~Lovett and J.~Sommars, Strong divisibility,
cyclotomic polynomials, and iterated polynomials, \emph{Amer. Math. Monthly}
\textbf{120} (2013), 519--536.

\bibitem{BouslaFarhi} S.~A.~Bousla and B.~Farhi, Identities and estimations involving
the least common multiple of strong divisibility sequences, \emph{C. R. Math. Acad.
Sci. Paris} \textbf{358} (2020), 481--487.

\bibitem{BhavaleAware} A.~N.~Bhavale and B.~P.~Aware, Counting of lattices on up to
three reducible elements, \emph{J. Indian Math. Soc.} \textbf{92} (2025), 512--529.

\bibitem{BruhnSchaudt} H.~Bruhn and O.~Schaudt, The journey of the union-closed sets
conjecture, \emph{Graphs Combin.} \textbf{31} (2015), 2043--2074.

\bibitem{CE} P.~J.~Cameron and P.~Erd\H{o}s, On the number of sets of integers with
various properties, in \emph{Number Theory} (Banff, 1988), de Gruyter, Berlin, 1990,
61--79.

\bibitem{Carmichael} R.~D.~Carmichael, On the numerical factors of the arithmetic
forms $\alpha^n\pm\beta^n$, \emph{Ann. of Math. (2)} \textbf{15} (1913), 30--70.

\bibitem{dBE} N.~G. de~Bruijn and P.~Erd\H{o}s, On a combinatorial problem,
\emph{Indag. Math.} \textbf{10} (1948), 421--423.

\bibitem{LPP} H.~Liu, P.~P.~Pach and R.~Palincza, The number of maximum primitive
sets of integers, \emph{Combin. Probab. Comput.} \textbf{30} (2021), 781--795.

\bibitem{KulosmanMiller} H.~Kulosman and A.~Miller, A note about finite lower
semilattices whose set of join-reducible elements is totally ordered,
\emph{Far East J. Math. Sci. (FJMS)} \textbf{87} (2014), 195--205.

\bibitem{McNew} N.~McNew, Counting primitive subsets and other statistics of the
divisor graph of $\{1,2,\ldots,n\}$, \emph{European J. Combin.} \textbf{92} (2021),
103237.

\bibitem{Nowicki} A.~Nowicki, Strong divisibility and LCM-sequences, \emph{Amer.
Math. Monthly} \textbf{122} (2015), 958--966.

\bibitem{Otter} R.~Otter, The number of trees, \emph{Ann. of Math. (2)}
\textbf{49} (1948), 583--599.

\bibitem{HeitzigReinhold} J.~Heitzig and J.~Reinhold, Counting finite lattices,
\emph{Algebra Universalis} \textbf{48} (2002), 43--53.

\bibitem{GebhardtTawn} V.~Gebhardt and S.~Tawn, Constructing unlabelled lattices,
\emph{J. Algebra} \textbf{545} (2020), 213--236.

\bibitem{KlotzLucht} W.~Klotz and L.~Lucht, Endliche Verb\"ande,
\emph{J. Reine Angew. Math.} \textbf{247} (1971), 58--68.

\bibitem{KleitmanWinston} D.~J.~Kleitman and K.~J.~Winston, The asymptotic number
of lattices, \emph{Ann. Discrete Math.} \textbf{6} (1980), 243--249.

\bibitem{Poonen} B.~Poonen, Union-closed families, \emph{J. Combin. Theory Ser. A}
\textbf{59} (1992), 253--268.

\bibitem{TPW} N.~K.~Thakare, M.~M.~Pawar and B.~N.~Waphare, A structure theorem for
dismantlable lattices and enumeration, \emph{Period. Math. Hungar.} \textbf{45}
(2002), 147--160.
\end{thebibliography}
\end{document}